\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,left=27mm,right=27mm,top=25mm,bottom=27mm]{geometry}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage[expansion=false]{microtype}
\usepackage{booktabs,array,longtable,enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Symplectic realization of Chow classes and intersection pairings on a common surface},pdfauthor={Chunqing Liu and Chuyu Liu},pdfsubject={Prescribed second and fourth Chern classes, finite covers, common surface pairings; CC BY 4.0},pdfkeywords={Hodge standard conjecture, algebraic cycles, symplectic vector bundles, prescribed Chern classes, finite covers, isotropic reduction, determinantal hypersurfaces}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\Q}{\mathbb Q}

\newcommand{\Z}{\mathbb Z}

\newcommand{\PP}{\mathbb P}
\newcommand{\CH}{\operatorname{CH}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\OO}{\mathcal O}
\newcommand{\cH}{\mathbb H}

\DeclareMathOperator{\rk}{rk}

\allowdisplaybreaks[2]
\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.1em}
\setlist[itemize]{leftmargin=1.6em}
\title[Symplectic realization and surface detection]{Symplectic realization of Chow classes\texorpdfstring{\\}{ }and intersection pairings on a common surface}
\author{Chunqing Liu}
\author{Chuyu Liu}
\date{4 January 2027}
\thanks{\copyright\ 2027 Chunqing Liu and Chuyu Liu. This work is licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}
\begin{document}
\begin{abstract}
Over an algebraically closed field of arbitrary characteristic, we give
two constructions of symplectic bundles with prescribed Chow classes.
On a smooth projective $d$-fold, a given symplectic bundle can be replaced
by one of any even rank $r\geq\max\{2,d\}$ with the same integral second
Chern class. Consequently every integral codimension-two class $z$ on a
fourfold admits $c_2(F)=2z$ for a rank-four symplectic bundle on the
original variety. In this original-base construction, a finite
symplectic flag multisection admits very ample canonical bundle, two
independent relative numerical divisor directions, and, for a primitive
input, a three-test criterion on the quadratic span of the three
specified divisor classes. Allowing a finite surjection $g:X'\to X$ with smooth
integral projective source, we realize an arbitrary pair
$\alpha\in\CH^2(X)_{\Q}$ and $\beta\in\CH^4(X)_{\Q}$ simultaneously as
$c_2(F)=g^*\alpha$ and $c_4(F)=g^*\beta$. The additional construction is
a sequence of three actual symplectic modifications that fixes $c_2$
and changes $c_4$ by any rational fourth-power term, with a generation
bound proved at every step. Classical finite-root and flag constructions
then give two integral divisor classes with prescribed sum of squares
and mixed fourth product. Finally two prescribed class pairs can be
realized on one finite cover and detected on one smooth surface:
$(g\circ j)_*(R_1R_2)=\deg(g)\alpha_1\alpha_2$ in rational Chow.
The primitive pairing and a related node count are recovered exactly;
their universal sign is not determined by these constructions.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:introduction}

Realizing an algebraic cycle by a Chern class is useful only to the extent
that the realization retains the data needed in the subsequent argument.
In codimension two, an additive correction by an ample square changes a
prescribed intersection product. In dimension four, controlling the
second Chern class alone leaves the fourth Chern class unconstrained.
We address these two issues by separate constructions: exact integral
second-class preservation on the original base, and simultaneous
prescription of both even Chern classes after a finite change of base.
We then carry the specified classes to an actual common surface and
recover their product, with the degree of the finite morphism recorded.

Throughout, $k$ is an algebraically closed field. A symplectic bundle means
a vector bundle with a perfect alternating bilinear form valued in
$\OO_X$. Alternation, including $\omega(v,v)=0$, is part of the definition
also when $\operatorname{char} k=2$. Varieties in the main statements are
integral. Unless a subscript is displayed, Chow groups have integer
coefficients; Section~\ref{sec:even-chern-prescription} explicitly uses
rational Chow. A finite surjection with smooth source is not required
to be smooth or \'etale.

\subsection{Integral realization on the original base}
If $X$ is smooth and projective of dimension $d$, $E$ is a symplectic
bundle, and $r$ is even with $r\geq\max\{2,d\}$, the main construction
produces a symplectic bundle $F$ of rank $r$ on the same $X$ with
\begin{equation}\label{eq:intro-reduction}
                    c_2(F)=c_2(E)\quad\text{in }\CH^2(X).
\end{equation}
The construction preserves the second Chern class, whereas the fourth
Chern class can change. Combined with the classical leading Chern class
formula for a coherent sheaf supported in codimension two, this gives,
for $d\geq2$,
\begin{equation}\label{eq:intro-realization}
 \forall z\in\CH^2(X)\quad
 \exists F\text{ symplectic of rank }2\lceil d/2\rceil:
                         \quad c_2(F)=2z.
\end{equation}
In dimension four the rank is four. The equality is integral, not merely
numerical. For a rational class $z$, clearing a denominator gives
$c_2(F)=2az$ for a positive integer $a$. The factor two in
\eqref{eq:intro-realization} is an integer multiplier in a Chow group;
the proof never divides by the characteristic.

Kleiman's theorem \cite[\S5, Theorem~5.2]{Kleiman1969} provides ordinary
bundles of rank at most $d$ realizing codimension-two classes modulo an
integral multiple of a hyperplane square. Hyperbolization and isotropic
reduction are classical. The construction below cancels the entire square
correction at the specified rank on the original projective base.

Reduction along an isotropic line $\OO_X(-\ell H)$ changes $c_2$ by
$+\ell^2H^2$. If preliminary reductions have accumulated the correction
$c_0H^2$, choose $\ell$ such that $c=c_0+\ell^2$ is odd and put
\begin{equation}\label{eq:intro-balancing}
 m=(c-1)/2,\qquad N=(c+1)/2,\qquad N^2-m^2=c.
\end{equation}
A hyperbolic plane with line factors $\OO_X(\pm NH)$ contributes
$-N^2H^2$; a final reduction by $\OO_X(-mH)$ contributes $m^2H^2$.
These terms cancel all preceding corrections. Since the intermediate
bundle depends on $\ell$ and $m$ is arithmetically prescribed, a uniform
generation estimate is obtained from a surjection from a fixed exterior
square. A generated direct summand of rank $r+1>d$ then supplies a
nowhere vanishing section.

\subsection{Prescribing the pair after finite pullback}
Theorem~\ref{thm:even-chern-prescription} gives a different form of
realization. For arbitrary
$\alpha\in\CH^2(X)_{\Q}$ and $\beta\in\CH^4(X)_{\Q}$ on a fourfold,
it produces one finite surjection $g:X'\to X$, with $X'$ smooth
integral projective, and a rank-four symplectic bundle with
\begin{equation}\label{eq:intro-pair}
                         (c_2(F),c_4(F))=(g^*\alpha,g^*\beta).
\end{equation}
This controls Chow classes, including the degree-zero part of
$\CH^4(X)_{\Q}$, rather than only Chern numbers. A further finite
symplectic flag multisection gives integral divisor classes $x,y$ with
\begin{equation}\label{eq:intro-two-squares}
                x^2+y^2=-f^*\alpha,\qquad x^2y^2=f^*\beta
                                  \quad\text{in rational Chow.}
\end{equation}

The construction of \eqref{eq:intro-pair} uses an explicit
correction of the fourth Chern class. A hyperbolic addition followed by isotropic
line reduction changes the Chern polynomial by
\begin{equation}
                  c(E')=c(E)\frac{1-N^2H^2}{1-m^2H^2}.
\end{equation}
Three such operations can have zero total quadratic increment and
arbitrary prescribed quartic increment. In their geometric realization,
the twists belong to one generated-root lattice, and the generation
bound at step $i$ is computed from the preceding one. Thus the later
sections exist for the arithmetically prescribed twists. This is the
content of Proposition~\ref{prop:fourth-class-controller}.

The finite-root input is the classical Bloch--Gieseker lemma
\cite[Lemma~2.1]{BlochGieseker1971}. Sumihiro's finite splitting and
divisor-generation theorems \cite[Theorems~2.1 and~3.2]{Sumihiro1982},
together with polarization and interpolation, provide the reduction of
arbitrary target classes to finite sums of very ample divisor powers.
Those tools are separated from the quartic correction: splitting
an existing bundle alone preserves its already determined $c_4$.
The original-base integral theorem and the finite-cover rational theorem
retain different data and are stated separately throughout.

The integral realization also admits a controlled flag multisection of
the original bundle, without first changing the base to prescribe its
fourth class. Corollary~\ref{cor:f01-enhanced-cover} shows that the new
fourfold can have very ample canonical bundle, Picard number larger by
exactly two, and two numerically independent divisor directions modulo
pullbacks. Under the original full primitivity condition, the numerical
primitive test on the quadratic span of the pulled-back polarization and
these two directions reduces to three tests. This assertion concerns
the original-base realization, not an arbitrary composite cover prescribing
both even Chern classes.

\subsection{A surface carrying the prescribed product}
Let $F_1,F_2$ be rank-four symplectic bundles on a fourfold, put
$z_i=c_2(F_i)$, and fix a very ample divisor $H$. For every sufficiently
large even $t$, independent general maps
\begin{equation}
       \OO_X^4\longrightarrow F_i(tH),\qquad i=1,2,
\end{equation}
have determinant threefolds meeting in a smooth integral surface
$j:S\hookrightarrow X$. Their kernel lines define integral divisor
classes $R_1,R_2$ on $S$, satisfying
\begin{align}
 j_*(R_1R_2)&=z_1z_2,\label{eq:intro-cross}\\
 j_*(R_i^2)&=-20t^4H^4-4t^2H^2z_i
                         \quad\text{in }\CH^4(X).
                         \label{eq:intro-diagonal}
\end{align}
Both divisor classes live on this one surface. A repeated bundle still
requires two independently chosen maps.

If each $z_i$ is numerically primitive, meaning
\begin{equation}\label{eq:intro-primitive}
             \deg_X(z_iHD)=0\quad\text{for every divisor }D\text{ on }X,
\end{equation}
then $R_i$ is orthogonal to all ambient divisor restrictions. With
$w=\deg_XH^4$ and $b=\deg_X(z_1z_2)$, the Gram matrix is
\begin{equation}\label{eq:intro-gram}
             \begin{pmatrix}-20t^4w&b\\ b&-20t^4w\end{pmatrix}.
\end{equation}
The surface Hodge index theorem gives $|b|\leq20t^4w$. For a repeated
bundle, the node count $N_t$ of either determinant satisfies
\begin{equation}\label{eq:intro-nodes}
                    N_t=20t^4w+\deg_X z^2.
\end{equation}
The threshold $N_t\geq20t^4w$ is equivalent to nonnegativity of the
specified self-intersection. The identity alone does not determine that threshold.

There is an exact connection between the two-class realization and this
detector. Given two arbitrary pairs $(\alpha_i,\beta_i)$, we apply the
finite-cover construction successively and pull the first bundle to the
second cover. On the resulting single $X'$, both bundles have the
specified pulled-back Chern classes. Theorem~\ref{thm:transport-common-surface}
then supplies one $j:S\hookrightarrow X'$ with
\begin{equation}\label{eq:intro-transport}
           (g\circ j)_*(R_1R_2)=\deg(g)\alpha_1\alpha_2
                                      \quad\text{in }\CH^4(X)_{\Q}.
\end{equation}
Full primitivity survives every finite stage, including divisor tests
not pulled back from the base, by the projection formula. The pullback
is injective on rational Chow and multiplies self-intersection degrees
by $\deg(g)$. Thus the specified classes and their pairings are explicitly
tracked along this construction.

\subsection{Structure of the paper}
The realization theorems give existence bounds for the rank and multiplier.
The common-surface formulas recover the intersection pairing in every
characteristic. They reformulate the sign question without deciding it
or establishing numerical-to-homological equivalence.

Section~\ref{sec:reduction} proves integral second-class preservation on
the original base. Section~\ref{sec:even-chern-prescription} proves the
finite-cover prescription of both even classes and its two-divisor
consequence. Sections~\ref{sec:determinants} and~\ref{sec:surface}
establish the determinantal formulas; Section~\ref{sec:transport} joins
them to the specified classes. The final sections analyze the primitive
pairing and compare the constructions with previous realization,
monad, finite-cover, and affine stability results. The arguments are independent of the positive-characteristic Hodge
standard conjecture.

\section{Integral classes and symplectic reduction}\label{sec:reduction}

We work on a smooth integral projective variety $X$ of dimension $d$ over
an algebraically closed field. All Chern classes in the proof lie in the
integral Chow ring. Write $G(aH)=G\otimes\OO_X(aH)$ for a bundle $G$ and
a very ample divisor $H$.

\begin{lemma}[A section above the dimension]\label{lem:section}
A globally generated bundle $G$ of rank greater than $d$ has a nowhere
vanishing section. Consequently every bundle of rank greater than $d$
contains a line subbundle $\OO_X(-aH)$ for all sufficiently large $a$.
Here and below a subbundle has locally free quotient.
\end{lemma}
\begin{proof}
The incidence of pairs $(x,s)$ with $s(x)=0$ inside
$X\times H^0(X,G)$ has dimension
$d+\dim H^0(X,G)-\rk G<\dim H^0(X,G)$. Its image in the section space
is closed because $X$ is projective. A section outside this image is
nowhere zero, hence locally a direct summand. Apply this to $G(aH)$,
which is globally generated for $a$ large by Serre vanishing. This is the
classical section argument; compare \cite[Remark~4.8]{Kleiman1969}.
\end{proof}

\begin{lemma}[Isotropic line reduction]\label{lem:isotropic}
Let $E$ be symplectic and let $L\subset E$ be a line subbundle. Then
$L$ is isotropic and $E_L=L^\perp/L$ is symplectic of rank $\rk E-2$.
Moreover,
\begin{equation}\label{eq:isotropic-classes}
 [E_L]=[E]-[L]-[L^\vee],\qquad
 c(E_L)=\frac{c(E)}{1-c_1(L)^2},\qquad
 c_2(E_L)=c_2(E)+c_1(L)^2.
\end{equation}
\end{lemma}
\begin{proof}
Alternation makes $L$ isotropic. The perfect form gives a surjection
$E\to L^\vee$ with kernel $L^\perp$. Locally choose a generator $u$ of
$L$ and a section $v$ with $\omega(u,v)=1$. Their span has form matrix
$\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$, which is
invertible in every characteristic. Its orthogonal complement identifies
with $E_L$ and has a perfect alternating form. The exact sequences
\begin{equation}
 0\longrightarrow L^\perp\longrightarrow E\longrightarrow L^\vee
 \longrightarrow0,\qquad
 0\longrightarrow L\longrightarrow L^\perp\longrightarrow E_L
 \longrightarrow0
\end{equation}
give all identities in \eqref{eq:isotropic-classes}. In particular, line
reduction adds a square to $c_2$; it does not in general preserve it.
\end{proof}

\begin{lemma}[Uniform generation for a moving quotient]\label{lem:uniform}
Fix a symplectic bundle $U$ and an integer $b_0$ such that
$(\bigwedge^2U)(bH)$ is generated for every $b\geq b_0$.
Let $\OO_X(-\ell H)\subset U$ be any line subbundle and let $U'$ be
its isotropic reduction. If $m-\ell\geq b_0$, then $U'(mH)$ is generated.
\end{lemma}
\begin{proof}
Let $\phi:U\to\OO_X(\ell H)$ be the induced surjection and set
$K=\ker\phi$. Contraction gives
\begin{equation}
 \bigwedge^2U\longrightarrow K(\ell H),\qquad
 u\wedge v\longmapsto u\otimes\phi(v)-v\otimes\phi(u).
\end{equation}
This is surjective: after locally splitting $\phi$, wedge an element of
$K$ with a lift of a generator of the target line. Composing with the
quotient $K(\ell H)\to U'(\ell H)$ and twisting gives a surjection
\begin{equation}\label{eq:uniform-surjection}
 (\bigwedge^2U)((m-\ell)H)\longrightarrow U'(mH).
\end{equation}
The source is generated by the hypothesis on $b_0$. The estimate depends
on the fixed $U$, not on the choice of section or its quotient.
\end{proof}

\begin{theorem}[Reduction preserving the second Chern class]
\label{thm:rank-reduction}
Let $r$ be even with $r\geq\max\{2,d\}$. For every symplectic bundle $E$
on $X$, there is a symplectic bundle $F$ of rank $r$ on $X$ such that
\begin{equation}
                       c_2(F)=c_2(E)\quad\text{in }\CH^2(X).
\end{equation}
\end{theorem}
\begin{proof}
If $\rk E<r$, add trivial hyperbolic planes; if $\rk E=r$, use $E$.
Assume henceforth that $\rk E\geq r+2$. Repeatedly apply
Lemmas~\ref{lem:section} and \ref{lem:isotropic} until reaching a fixed
symplectic bundle $U$ of rank $r+2$. Each removal is from rank greater
than $d$, so the section argument applies. For an integer $c_0\geq0$,
\begin{equation}\label{eq:accumulated-square}
                       c_2(U)=c_2(E)+c_0H^2.
\end{equation}
Here $c_0$ is the sum of the squared twists used in these reductions;
if none were needed, $c_0=0$.

Choose $b_0\geq0$ such that $(\bigwedge^2U)(bH)$ is generated for every
$b\geq b_0$. Choose a sufficiently large positive integer $\ell$ with
$U(\ell H)$ generated, and such that
\begin{equation}\label{eq:balanced-integers}
 c=c_0+\ell^2\text{ is odd},\qquad
 m=\frac{c-1}{2},\qquad N=\frac{c+1}{2},\qquad m-\ell\geq b_0.
\end{equation}
One parity of $\ell$ makes $c$ odd. Along that parity $m-\ell$ tends
to infinity, so all these requirements can be met simultaneously.
The resulting integers satisfy
\begin{equation}\label{eq:difference-of-squares}
                         N-m=1,\qquad N^2-m^2=c.
\end{equation}
The divisions by two in \eqref{eq:balanced-integers} define integers;
no field element is being inverted.

Reduce $U$ along a line $\OO_X(-\ell H)$ obtained from a nowhere
vanishing section, and denote the rank-$r$ result by $U_r$. Then
$c_2(U_r)=c_2(E)+cH^2$. Lemma~\ref{lem:uniform} proves that $U_r(mH)$
is generated, although $U_r$ depends on the chosen $\ell$ and section.

For a bundle $V$, let $\cH(V)=V\oplus V^\vee$ with its hyperbolic
alternating form. Form the actual symplectic bundle
\begin{equation}
                         B=U_r\oplus\cH(\OO_X(NH)).
\end{equation}
The twist $B(mH)$ contains the globally generated direct summand
\begin{equation}\label{eq:generated-summand}
                   U_r(mH)\oplus\OO_X((N+m)H)
\end{equation}
of rank $r+1>d$. A nowhere vanishing section of this summand gives a
line subbundle $\OO_X(-mH)\subset B$. The complementary summand of
$B(mH)$ is $\OO_X((m-N)H)=\OO_X(-H)$; its generation is not needed.

Reduce $B$ along this line. The result $F$ has rank $r$ and
\begin{align}
 c_2(F)&=c_2(U_r)-N^2H^2+m^2H^2\\
       &=c_2(E)+(c-N^2+m^2)H^2=c_2(E).
\end{align}
All steps are operations on actual bundles with actual alternating
forms over the original $X$.
\end{proof}

\begin{lemma}[An actual bundle with a prescribed second Chern class]
\label{lem:ordinary-realization}
For every $\alpha\in\CH^2(X)$ there is a vector bundle $V$ with
$\det V\simeq\OO_X$ and $c_2(V)=\alpha$ in integral Chow.
\end{lemma}
\begin{proof}
Choose an integral cycle representative $\alpha=\sum_i n_i[Z_i]$.
Smoothness and projectivity give finite locally free resolutions of the
coherent sheaves $\OO_{Z_i}$. The classical leading Chern class formula
in codimension two is
\begin{equation}\label{eq:leading-chern}
       c_1([\OO_{Z_i}])=0,\qquad c_2([\OO_{Z_i}])=-[Z_i].
\end{equation}
We use the integral Riemann--Roch theorem without denominators; see
\cite[\S15.3]{Fulton1998}, and the explicit recorded formula in
\cite[Lemma~5.4]{Kleiman1969}. Its historical formulation is
\cite[p.~151, formula~(16)]{Grothendieck1958}. For a singular integral
$Z_i$, delete its singular locus, of ambient codimension at least three,
apply the smooth-immersion formula, and use integral Chow localization
in codimensions one and two.

Set $v=-\sum_i n_i[\OO_{Z_i}]\in K_0(X)$. It has rank zero, trivial
determinant, and $c_2(v)=\alpha$: the second Chern class is additive on
classes with $c_1=0$. Write $v=[A]-[R]$ for actual bundles. For large $e$
there is a surjection $\OO_X^s\to R^\vee(eH)$. Dualizing and twisting
gives a subbundle $R\hookrightarrow\OO_X(eH)^s$ with locally free
quotient $B$. Put $V=(A\oplus B)(-eH)$. Then
\begin{equation}\label{eq:actual-replacement}
            [V]-s[\OO_X]=v\otimes\OO_X(-eH)\quad\text{in }K_0(X).
\end{equation}
For a rank-zero virtual class $v$ and a line bundle $M$, the integral
twist formulas give
\begin{equation}
 c_1(v\otimes M)=c_1(v),\qquad
 c_2(v\otimes M)=c_2(v)-c_1(v)c_1(M).
\end{equation}
These follow by writing $v=[A]-[R]$ with $A,R$ of equal rank and applying
the ordinary Chern class formulas to each. Since $c_1(v)=0$,
\eqref{eq:actual-replacement} gives $c_1(V)=0$ and $c_2(V)=\alpha$.
Finally $\Pic(X)=\CH^1(X)$, so the determinant is trivial.
\end{proof}

\begin{theorem}[Integral symplectic realization]\label{thm:integral-realization}
Assume $d\geq2$. Every $\alpha\in\CH^2(X)$ has a symplectic realization
of rank $2\lceil d/2\rceil$ with
\begin{equation}
                         c_2(F)=2\alpha\quad\text{in }\CH^2(X).
\end{equation}
In particular the rank is four on a fourfold. For $z\in\CH^2(X)_\Q$
and any positive $a$ such that $az$ has an integral lift, one obtains
$c_2(F)=2az$ in $\CH^2(X)_\Q$.
\end{theorem}
\begin{proof}
Choose $V$ from Lemma~\ref{lem:ordinary-realization}. Its hyperbolization
$E=V\oplus V^\vee$ has the perfect alternating form
\begin{equation}
 ((u,\lambda),(v,\mu))\longmapsto\lambda(v)-\mu(u)
\end{equation}
and $c_2(E)=2c_2(V)-c_1(V)^2=2\alpha$. Apply
Theorem~\ref{thm:rank-reduction} with $r=2\lceil d/2\rceil$.
For a rational input, apply the integral statement to an integral lift
of $az$. No additional denominator is introduced.
\end{proof}

\begin{example}[The fourth Chern class can change]\label{ex:c4-change}
On $\PP^4$ with hyperplane class $h$, start with the standard symplectic
bundle $U=\OO^6$. The six cubic sections
$(x_0^3,x_1^3,x_2^3,x_3^3,x_4^3,0)$ have no common zero, so they give
$\OO(-3)\subset U$. Let $U_4$ be its isotropic reduction. Then
\begin{equation}
 c(U_4)=(1-9h^2)^{-1},\qquad
       (\bigwedge^2\OO^6)(1)\twoheadrightarrow U_4(4).
\end{equation}
Thus $U_4(4)$ is generated. The bundle
$U_4\oplus\cH(\OO(5))$, after twist by $4$, contains the generated
rank-five summand $U_4(4)\oplus\OO(9)$. A nowhere vanishing section
therefore permits reduction along $\OO(-4)$, giving a rank-four
symplectic bundle $F$ with
\begin{equation}\label{eq:c4-example}
 c(F)=\frac{1-25h^2}{(1-9h^2)(1-16h^2)}=1-144h^4
                  \quad\text{in }\Z[h]/(h^5).
\end{equation}
This works in every characteristic. The coefficient $-144$ belongs to
an integral Chow group. The second Chern class agrees with that of the
trivial bundle, but the fourth does not. In particular $F$ is not made
trivial by adding trivial hyperbolic planes. Theorem~\ref{thm:rank-reduction}
is a theorem about $c_2$, not stable isomorphism of bundles. The Witt classes modulo arbitrary
hyperbolic bundles are not compared here.
\end{example}

\section{Simultaneous prescription after finite pullback}
\label{sec:even-chern-prescription}

Throughout this section, $k$ is an algebraically closed field of arbitrary characteristic. We use rational Chow groups. The line bundles, vector bundles,
and alternating forms constructed in the proof are actual geometric
objects. A finite morphism with smooth source need not be smooth, \'etale,
or separable.

\begin{theorem}[Both even Chern classes after finite pullback]
\label{thm:even-chern-prescription}
Let $X$ be a smooth integral projective fourfold over an algebraically
closed field of arbitrary characteristic. For every ordered pair
\begin{equation}
             \alpha\in\CH^2(X)_{\Q},\qquad
             \beta\in\CH^4(X)_{\Q},
\end{equation}
there are a finite surjection $g:X'\to X$ from a smooth integral
projective fourfold and a rank-four symplectic bundle $F$ on $X'$ with
\begin{equation}\label{eq:both-even-classes}
              c_2(F)=g^*\alpha,\qquad c_4(F)=g^*\beta
                         \quad\text{in rational Chow.}
\end{equation}
The cover is allowed to depend on both prescribed classes.
\end{theorem}

The proof first realizes the second class and then corrects the actual
fourth-class error while preserving the second class. The key operation
is Proposition~\ref{prop:fourth-class-controller}. We first recall the
classical finite-cover inputs in the precise forms needed here.

\subsection{Finite covers and compatible roots}

\begin{lemma}[Generated roots; Bloch--Gieseker]
\label{lem:generated-root}
Let $V$ be a smooth integral projective variety over $k$, let $H$ be
very ample, and let $D>0$ be an integer. There is a finite surjection
$u:W\to V$ from a smooth integral projective variety and a globally
generated ample line bundle $M$ such that
\begin{equation}
                     M^{\otimes D}\simeq u^*\OO_V(H).
\end{equation}
\end{lemma}

\begin{proof}
This is the very ample case of \cite[Lemma~2.1]{BlochGieseker1971},
including its generated-root construction. For $D$ prime to the
characteristic, choose coordinates for the embedding by $H$ whose
coordinate strata meet $V$ transversely. Pull back by the coordinate
$D$th-power map of projective space and take a connected component.
The transversality condition makes the pullback smooth; finiteness
and dimension make the component surjective. The restricted
hyperplane bundle is the required generated ample root.

For a factor $p^e$ in $D$, first take the inverse Frobenius twist
$V^{(-e)}$ over the perfect field $k$. Its relative $p^e$-Frobenius
is a finite $k$-morphism to $V$ and pulls $H$ to the $p^e$th power of
its twisted line bundle. Apply the prime-to-$p$ construction there.
This formulation uses relative Frobenius, so all maps are over $k$;
see \cite[Section~33.36]{StacksFrobenius}.
\end{proof}

\begin{lemma}[Smooth finite multisections]\label{lem:finite-multisection}
Let $p:Z\to V$ be a smooth projective surjection with geometrically
integral fibres of dimension $r$, where $Z,V$ are smooth integral
projective varieties and $\dim V=n\geq1$. There is a smooth integral
complete intersection $W\subset Z$ of $r$ sufficiently high very ample
divisors such that $p|_W:W\to V$ is finite and surjective. If $r=0$,
take $W=Z$.
\end{lemma}

\begin{proof}
Fix a very ample line bundle on $Z$. We construct the cuts successively,
keeping every closed fibre nonempty and of pure dimension $j$, starting
with $j=r$. On the current smooth integral cut $Z_0$, denote the
restricted very ample class by $L$ and let $j>0$.

For an irreducible component $C$ of a closed fibre, choose $b+1$
distinct closed points on its support. Products of $b$ hyperplanes of
$L$ separate these points individually: for each selected point, choose
one hyperplane through each of the other points and avoiding the selected
one. Thus the space of sections of $bL$ vanishing identically on $C$
has codimension at least $b+1$ in $H^0(Z_0,bL)$. For a fixed fibre
there are finitely many such components.

Let $\mathcal B\subset |bL|\times V$ consist of pairs for which the
cut fibre has dimension at least $j$. This is closed, by upper
semicontinuity of fibre dimension for the proper universal cut.
For each closed $v\in V$, its fibre $\mathcal B_v$ is the finite union
of the linear subspaces containing the $j$-dimensional components of
$(Z_0)_v$. Consequently
\begin{equation}
             \dim\mathcal B\leq\dim|bL|+n-(b+1).
\end{equation}
Choose $b\geq n$. Since $V$ is proper, the projection of $\mathcal B$
to $|bL|$ is a proper closed subset. Outside it the divisor contains
no component of any closed fibre. Its intersection with every positive
dimensional projective component is nonempty by ampleness, and all
components of the cut fibre have dimension $j-1$ by the principal
ideal theorem. These assertions concern supports and allow nonreduced
fibres. Ordinary Bertini for the very ample system makes the same
general cut smooth and integral. Repeat this argument $r$ times.

The final cut is proper over $V$ with nonempty zero-dimensional closed
fibres. Upper semicontinuity excludes any positive-dimensional fibre;
proper quasi-finite morphisms are finite. Its image is closed and
contains all closed points of $V$, so the map is surjective.
\end{proof}

The finite-section method is classical; see
\cite[Theorem~2.1 and Lemma~2.3]{Sumihiro1982}, and compare the flag
constructions in \cite[Theorem~4.1 and Remark~4.3]{Langer2025}. The elementary argument
above makes the condition on \emph{every} fibre explicit. No control of
Picard numbers or separability is needed for the present theorem.

On a root cover from Lemma~\ref{lem:generated-root}, write $H=u^*H_0$.
For $q\in D^{-1}\Z$ set $\mathcal L_q=M^{\otimes Dq}$ and use $E(qH)$
to mean $E\otimes\mathcal L_q$. These are actual line bundles with
\begin{equation}
 \mathcal L_q\otimes\mathcal L_{q'}\simeq\mathcal L_{q+q'},
 \qquad c_1(\mathcal L_q)=qH\quad\text{in }\CH^1(W)_{\Q}.
\end{equation}
For $q\geq0$ they are globally generated. All twists in any one
construction below use powers of this \emph{same} root line bundle.

\subsection{An actual operation and its generation bound}

\begin{lemma}[One symplectic operation]\label{lem:even-chern-operation}
On a smooth integral projective fourfold with compatible root twists,
let $E$ be symplectic of rank four and suppose $E(dH)$ is globally
generated, where $d\in D^{-1}\Z_{\geq0}$. If
$m,N\in D^{-1}\Z_{\geq0}$ and $m\geq d$, there is a rank-four
symplectic bundle $E'$ on the same fourfold satisfying, for
$\delta=m^2-N^2$,
\begin{align}
 c(E')&=c(E)\frac{1-N^2H^2}{1-m^2H^2},
                                      \label{eq:even-operation-total}\\
 c_2(E')&=c_2(E)+\delta H^2,
                                      \label{eq:even-operation-c2}\\
 c_4(E')&=c_4(E)+\delta H^2c_2(E)+m^2\delta H^4.
                                      \label{eq:even-operation-c4}
\end{align}
If also $N\geq d$, then $E'((d+m+N)H)$ is globally generated.
\end{lemma}

\begin{proof}
Adjoin a hyperbolic plane to form
$B=E\oplus\mathcal L_N\oplus\mathcal L_{-N}$.
The rank-five summand $E(mH)\oplus\mathcal L_{m+N}$ of $B(mH)$
is generated. By Lemma~\ref{lem:section} it has a nowhere vanishing
section, defining an isotropic line subbundle $\mathcal L_{-m}\subset B$.
Its isotropic reduction $E'$ is rank-four symplectic by
Lemma~\ref{lem:isotropic}. The exact sequences of that reduction give
\eqref{eq:even-operation-total}; expanding the ratio through codimension
four gives \eqref{eq:even-operation-c2}--\eqref{eq:even-operation-c4}.

The contraction in Lemma~\ref{lem:uniform} gives a surjection
$\bigwedge^2B\twoheadrightarrow E'(mH)$. The source decomposes as
\begin{equation}
 \bigwedge\nolimits^2E\ \oplus\ E(NH)\ \oplus\ E(-NH)\ \oplus\ \OO.
\end{equation}
After twisting by $(N+d)H$, the last three summands are generated.
The first is generated because
\begin{equation}
 (\bigwedge\nolimits^2E)((N+d)H)
       \simeq\bigwedge\nolimits^2(E(dH))\otimes\mathcal L_{N-d}.
\end{equation}
Hence its quotient $E'((m+N+d)H)$ is generated. This estimate holds
for every section used in the reduction, including in characteristic
two, since exterior powers of generated bundles are generated.
\end{proof}

\begin{corollary}[A prescribed square increment]
\label{cor:second-class-increment}
Let $V$ be a smooth integral projective fourfold, $H$ very ample,
and $E$ symplectic of rank four. For every $r\in\Q$ there are a
finite surjection $u:W\to V$ with smooth integral projective source
and a rank-four symplectic bundle $E'$ on $W$ such that
\begin{equation}
                    c_2(E')=u^*c_2(E)+r(u^*H)^2.
\end{equation}
\end{corollary}

\begin{proof}
For $r=0$ use the identity. Otherwise choose an integer $d\geq0$
with $E(dH)$ generated. For a sufficiently large rational $s>0$, put
\begin{equation}
              m=(s+r/s)/2,\qquad N=(s-r/s)/2.
\end{equation}
Then $m,N\geq d$ and $m^2-N^2=r$. Clear their denominators by one
generated root cover and apply Lemma~\ref{lem:even-chern-operation}.
The fourth-class change is allowed at this stage.
\end{proof}

\subsection{Changing the fourth class while fixing the second}

\begin{proposition}[Three-step fourth-class correction]
\label{prop:fourth-class-controller}
Let $V,H,E$ be as in Corollary~\ref{cor:second-class-increment}.
For every $r\in\Q$ there are a finite surjection $u:W\to V$ with
smooth integral projective source and a rank-four symplectic bundle
$E^\sharp$ on $W$ such that
\begin{equation}
 c_2(E^\sharp)=u^*c_2(E),\qquad
 c_4(E^\sharp)=u^*c_4(E)+r(u^*H)^4.
\end{equation}
\end{proposition}

\begin{proof}
The case $r=0$ is immediate. Choose an integer $d\geq0$ with
$E(dH)$ generated, and use the integer triples
\begin{equation}
            a=(1,4,16),\qquad b=(256,-68,1).
\end{equation}
Direct integer calculations give
\begin{equation}\label{eq:controller-cancellations}
 \sum_i a_ib_i=0,\qquad\sum_i a_i^3b_i=0,\qquad
 C:=\sum_i a_ib_i^3=15\,519\,504>0.
\end{equation}
Take a nonzero rational $\lambda$ of the sign of $r$, sufficiently
close to zero, and set
\begin{equation}\label{eq:controller-twists}
 T=\frac{r}{4C\lambda^3},\qquad
 m_i=a_iT+b_i\lambda,\qquad N_i=a_iT-b_i\lambda.
\end{equation}
Thus $T>0$. Prescribe generation indices
$d_0=d$ and $d_i=d_{i-1}+2a_iT$. For $1\leq i\leq3$,
\begin{equation}
 \min(m_i,N_i)-d_{i-1}
   =\left(a_i-2\sum_{j<i}a_j\right)T-|b_i\lambda|-d.
\end{equation}
The three coefficients of $T$ are $1,2,6$. As $\lambda$ tends to
zero with the chosen sign, $T$ tends to positive infinity. Hence
we can and do choose $\lambda$ so that
\begin{equation}\label{eq:controller-generation}
                         m_i,N_i\geq d_{i-1}\quad(1\leq i\leq3).
\end{equation}

All parameters are now fixed before the later bundles are constructed.
Choose one integer $D>0$ clearing every $m_i,N_i$, and apply
Lemma~\ref{lem:generated-root} once. On this cover retain $H,E$
for their pullbacks. Each $d_i=d+\sum_{j\leq i}(m_j+N_j)$ belongs
to the same root lattice. Starting from $E_0=E$, apply
Lemma~\ref{lem:even-chern-operation} successively with the three
pairs $(m_i,N_i)$. Inductively $E_i(d_iH)$ is generated, by
\eqref{eq:controller-generation} and the proved generation bound.
All three operations therefore exist on the same fourfold.

Put $\delta_i=m_i^2-N_i^2=4a_ib_iT\lambda$. The first equality in
\eqref{eq:controller-cancellations} gives $\sum_i\delta_i=0$, so
$c_2(E_3)=c_2(E_0)$. Keeping the intermediate second-class changes,
the complete fourth-class increment is
\begin{align}
 c_4(E_3)-c_4(E_0)
 &=\Bigl(\sum_i\delta_i\Bigr)H^2c_2(E_0)\\
 &\quad+\left(\sum_i m_i^2\delta_i+
                         \sum_{j<i}\delta_i\delta_j\right)H^4.
\end{align}
The first term is zero. Since $\sum_i\delta_i=0$, the remaining
coefficient equals
\begin{align}
 \sum_i m_i^2\delta_i+\sum_{j<i}\delta_i\delta_j
 &=\sum_i\left(m_i^2\delta_i-\tfrac12\delta_i^2\right)\notag\\
 &=\tfrac12\sum_i(m_i^4-N_i^4)\notag\\
 &=4T^3\lambda\sum_i a_i^3b_i+
                              4T\lambda^3\sum_i a_ib_i^3\notag\\
 &=4CT\lambda^3=r.\label{eq:controller-exact-increment}
\end{align}
Take $E^\sharp=E_3$. Fractions in these formulas are rational Chow
coefficients or indices of actual denominator-cleared twists. They
are not divisions in $k$. The construction includes characteristic two.
\end{proof}

\subsection{Divisor powers and the assembly of both classes}

\begin{lemma}[Classical expressions by very ample powers]
\label{lem:divisor-power-expression}
Let $V$ be a smooth integral projective fourfold and $j\in\{2,4\}$.
Every $\gamma\in\CH^j(V)_{\Q}$ admits a finite surjection $u:W\to V$
with smooth integral projective source and an expression
\begin{equation}
                    u^*\gamma=\sum_{\nu=1}^s q_\nu H_\nu^j,
\end{equation}
where $q_\nu\in\Q$ and the $H_\nu$ are integral very ample divisors.
\end{lemma}

\begin{proof}
This is also a consequence of \cite[Theorem~3.2]{Sumihiro1982},
by polarization and interpolation. We give the flag construction
to record the simultaneous finite-cover requirement explicitly.
Represent $\gamma$ by a finite rational sum of integral codimension-$j$
subvarieties $Z$. Resolve their structure sheaves by finitely many
vector bundles. The leading Chern-character formula is
$\operatorname{ch}_j([\OO_Z])=[Z]$; see
\cite[Lemma~5.4]{Kleiman1969} and \cite[Section~15.3]{Fulton1998}.
Take the fibre product over $V$ of the complete flag bundles of all
bundles in these resolutions. It is smooth integral projective with
smooth geometrically integral fibres. By
Lemma~\ref{lem:finite-multisection}, it has a smooth integral fourfold
finite and surjective over $V$; for relative dimension zero use $V$.

On this fourfold the resolution bundles have filtrations by actual
line bundles. Additivity of the Chern character expresses the pullback
of $\gamma$ as a rational linear combination of $j$th powers of
integral divisor classes, using $\operatorname{ch}_j(L)=c_1(L)^j/j!$.
Exactness of the pulled-back coherent resolutions is not required:
we pull back their vector-bundle $K$-classes and Chern characters.

For a divisor $D_0$ in this expression, fix a very ample divisor $A$
and choose $j+1$ distinct sufficiently large positive integers $n_i$
such that $D_0+n_iA$ is very ample. Lagrange interpolation for
$(D_0+TA)^j$ expresses its constant term $D_0^j$ as a rational linear
combination of the $(D_0+n_iA)^j$. Apply this to every term.
Interpolation takes place in a vector space over $\Q$, irrespective
of the characteristic of $k$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:even-chern-prescription}]
Apply Lemma~\ref{lem:divisor-power-expression} to $\alpha$. On its
finite cover write the pulled-back class as $\sum q_\nu H_\nu^2$,
and start with the trivial rank-four symplectic bundle. Add the terms
successively by Corollary~\ref{cor:second-class-increment}.
After earlier finite pullbacks, the next $H_\nu$ remains ample.
Choose a positive multiple $nH_\nu$ that is very ample on the current
fourfold and use $q_\nu H_\nu^2=(q_\nu/n^2)(nH_\nu)^2$.
Serre generation applies to the actual bundle present at this step.
All previously obtained equalities are preserved by pullback.

Let $g_1:V_1\to X$ be the resulting composite and $E_1$ the bundle,
so $c_2(E_1)=g_1^*\alpha$. Form the \emph{actual} error
\begin{equation}
                  \varepsilon=g_1^*\beta-c_4(E_1)
                                     \in\CH^4(V_1)_{\Q}.
\end{equation}
Apply Lemma~\ref{lem:divisor-power-expression} to this error and
pull back $E_1$. Correct the resulting finite sum of fourth powers
by Proposition~\ref{prop:fourth-class-controller}, one term at a time.
At a later step use a very ample multiple of the pulled-back ample
divisor, replacing its coefficient $q$ by $q/n^4$.
Every correction preserves the current second class and changes the
fourth class by exactly its specified term. There are only finitely
many operations. The composite $g:X'\to X$ is finite and surjective,
with smooth integral projective source; its final rank-four symplectic
bundle has both equalities in \eqref{eq:both-even-classes}.
\end{proof}

\subsection{Two actual divisor classes}

\begin{corollary}[Prescribed sum of squares and fourth product]
\label{cor:prescribed-two-divisors}
For $X,\alpha,\beta$ as in Theorem~\ref{thm:even-chern-prescription},
there are a finite surjection $f:Y\to X$ with smooth integral projective
source and integral divisor classes $x,y\in\CH^1(Y)$ such that
\begin{equation}\label{eq:prescribed-two-squares}
              x^2+y^2=-f^*\alpha,\qquad x^2y^2=f^*\beta
                                    \quad\text{in rational Chow.}
\end{equation}
If $h$ is ample on $X$ and $\deg_X(h\alpha D)=0$ for every divisor
$D$ on $X$, then $P=f^*h$ is ample and
\begin{equation}
       \deg_Y\bigl(P(x^2+y^2)D'\bigr)=0
                         \quad\text{for every divisor }D'\text{ on }Y.
\end{equation}
\end{corollary}

\begin{proof}
Choose $g:X'\to X,F$ as in the theorem. Take the two-stage symplectic
flag $W_1=\PP_{\rm lines}(F)$ and
$W=\PP_{\rm lines}(L_1^\perp/L_1)$, with tautological lines $L_1,L_2$.
The projection $p:W\to X'$ is smooth projective of relative dimension
four with geometrically integral fibres. On $W$ put
$x=c_1(L_1^\vee),\ y=c_1(L_2^\vee)$, with pullbacks implicit.
The symplectic exact sequences give the integral identity
\begin{equation}
                         p^*c(F)=(1-x^2)(1-y^2).
\end{equation}
Restrict to a finite smooth multisection $Y$ given by
Lemma~\ref{lem:finite-multisection}. Its actual line bundles supply
the integral $x,y$, and the two components of this identity give
\eqref{eq:prescribed-two-squares} for the composite $f:Y\to X$.
For any divisor $D'$ on $Y$, the projection formula gives
\begin{equation}
 \deg_Y\bigl(P(x^2+y^2)D'\bigr)=-\deg_X(h\alpha f_*D')=0.
\end{equation}
Here $f_*D'$ is a divisor cycle on the smooth base. Finiteness makes
$f^*h$ ample.
\end{proof}

\begin{remark}\label{rem:two-squares-boundary}
The divisor classes $x,y$ are integral, while the equalities with
the arbitrary prescribed targets are in rational Chow. The construction does not imply that they are nef. Setting $\beta=0$ gives $x^2y^2=0$, and setting
$\beta=\alpha^2/4$ gives $(x^2-y^2)^2=0$. Neither equality alone implies
numerical triviality of the underlying codimension-two class.
The theorem also does not prescribe arbitrary $c_2,c_4$ on the original
$X$: its finite change of base is part of the conclusion.
\end{remark}

\subsection{Divisor rank and primitive tests on the original-base cover}
\label{subsec:original-base-flag}

For the realization on the original fourfold in
Theorem~\ref{thm:integral-realization}, the final flag multisection can
be chosen with additional control of its numerical divisor space.

\begin{corollary}[Two independent divisor directions and three primitive tests]
\label{cor:f01-enhanced-cover}
Let $X$ be a smooth integral projective fourfold over an algebraically
closed field of arbitrary characteristic. Fix a very ample divisor
$h$, a class $z\in\CH^2(X)_{\Q}$, and a positive integer $a$ such that
$az$ has an integral lift. Choose the rank-four symplectic bundle $F$
on $X$ supplied by Theorem~\ref{thm:integral-realization}, with
$c_2(F)=2az$ in rational Chow.

There are a finite surjection $f:Y\to X$ from a smooth integral
projective fourfold and integral divisor classes $x,y$ on $Y$ such that
$K_Y$ is very ample and
\begin{equation}\label{eq:original-base-flag-squares}
 x^2+y^2=-2af^*z,\qquad x^2y^2=f^*c_4(F)
                    \quad\text{in rational Chow.}
\end{equation}
The classes $x,y$ are independent modulo $f^*N^1(X)_{\Q}$, and
\begin{equation}\label{eq:original-base-flag-rho}
                      \rho(Y)=\rho(X)+2.
\end{equation}
Here $N^i$ denotes numerical cycle classes of codimension $i$,
$\rho$ denotes the numerical divisor rank, and $P=f^*h$ is ample.
In addition,
\begin{equation}\label{eq:original-base-flag-degree}
 \deg_Y((x^2+y^2)^2)=4a^2\deg(f)\deg_X(z^2).
\end{equation}

Assume moreover that $hz=0$ in $N^3(X)_{\Q}$. Then
$x^2+y^2$ is numerically $P$-primitive against every divisor on $Y$.
Put $U=\langle P,x,y\rangle_{\Q}\subset N^1(Y)_{\Q}$.
For any $w$ in the image of $\operatorname{Sym}^2 U\to N^2(Y)_{\Q}$,
the full primitive condition $\deg_Y(PwD)=0$ for every divisor
class $D$ is equivalent to the three equations
\begin{equation}\label{eq:original-base-flag-three-tests}
          \deg_Y(PwP)=\deg_Y(Pwx)=\deg_Y(Pwy)=0.
\end{equation}
\end{corollary}

\begin{proof}
Use the two-stage flag tower from the proof of
Corollary~\ref{cor:prescribed-two-divisors}, now starting with $F$ on
$X$ itself. Write $p_1:W_1\to X$, $p_2:W\to W_1$ and $p=p_1p_2$.
We continue to write $x,y$ for the dual tautological classes on the
tower, and for their subsequent restrictions. The numerical divisor
space of $W$ is the direct sum of $p^*N^1(X)_{\Q}$ and the two
tautological directions. Indeed the Picard formula for each projective
bundle gives a single extra generator. A line in the projective
fibre tests that generator, and pullback of numerical divisor classes
is injective by the projective bundle push-forward formula.

Choose large positive integers $r,s$ so that
$x+r p_1^*h$ on $W_1$ and
$L=y+s p_2^*(x+r p_1^*h)$ on $W$ are very ample. Take the four
successive cuts in Lemma~\ref{lem:finite-multisection} by sufficiently
high multiples of this same $L$. Their choice can be made with the
following extra requirement: at each previous smooth integral
variety $V$, of dimension $d\geq5$, take the next cut $V'$ in
$|bL|$ with $b$ sufficiently large that
\begin{equation}\label{eq:original-base-flag-vanishing}
 H^i(V,\OO_V(-nbL))=0\quad(1\leq i\leq3,\ n\geq1).
\end{equation}
Such a bound on $b$ exists by Serre duality and Serre vanishing
for $\omega_V(nbL)$, since $d-i>0$ and $nb\geq b$.
Here $L$ denotes the restriction to $V$.
The restriction sequence for $\OO_{V'}(-nbL)$ then yields
$H^i(V',\OO_{V'}(-nbL))=0$ for $i=1,2$ and every $n\geq1$.
All closed-point local rings of $V$ are regular of dimension at
least five, so the depth and parafactoriality conditions of
\cite[Expos\'e~XII, Corollary~3.6]{SGA2} are fulfilled.
That corollary gives the isomorphism
$\Pic(V)\to\Pic(V')$.
These are algebraic depth and cohomology arguments, without Kodaira
vanishing or a restriction on the characteristic.

The numerical restriction is also injective: if $D|_{V'}$ is
numerically zero, then for every numerical divisor class $E$ on $V$
the projection formula gives
\begin{equation}\label{eq:original-base-flag-numerical}
 \deg_V(DE(bL)^{d-2})
 =\deg_{V'}\bigl((D|_{V'})(E|_{V'})(bL|_{V'})^{d-3}\bigr)=0.
\end{equation}
The ordinary divisor index theorem on $V$ gives a nondegenerate
pairing on $N^1(V)_{\Q}$ for this ample class; hence $D=0$ in
$N^1(V)_{\Q}$. Surjectivity follows from the Picard isomorphism.
The composition of all four restrictions identifies
$N^1(Y)_{\Q}$ with $N^1(W)_{\Q}$ and proves
\eqref{eq:original-base-flag-rho} and independence modulo pullback.
For the last cut the integer $b$ may also be chosen so large that
$K_V+bL$ is very ample; by adjunction its restriction $K_Y$ is
very ample. These extra lower bounds on the cut degrees do not
interfere with the fibre-avoidance and Bertini choices.

The same flag Chern identity as in
Corollary~\ref{cor:prescribed-two-divisors} gives
\eqref{eq:original-base-flag-squares}; the degree formula
\eqref{eq:original-base-flag-degree} and full primitivity of
$x^2+y^2$ when $hz=0$ numerically follow by the projection formula.

To see the additional three-test assertion, lift $U$ to the span
of $p^*h,x,y$ on $W$. The push-forward of a triple product of these
directions on $Y$ is the push-forward by $p$ of the lifted triple
product times the four cut classes, which are all multiples of
$L$. The two projective bundle push-forward formulas express it
as a weighted-homogeneous polynomial of degree three in $h$ and
the Chern classes of $F$: the first push-forward uses
$c(L_1^\perp/L_1)=p_1^*c(F)/(1-x^2)$.
The symplectic flag identity and projective bundle injectivity
give $c_1(F)=c_3(F)=0$. With $c_2(F)=2az$ the only possible
terms of degree three are multiples of $h^3$ and $hz$.
Consequently under the numerical primitivity hypothesis,
\begin{equation}\label{eq:original-base-flag-triples}
                         f_*(U^3)\subset\Q h^3
                                     \quad\text{in }N^3(X)_{\Q}.
\end{equation}
Here $U^3$ is the linear span of products of three elements of
$U$. By the independence and rank calculation, the classes
$f^*D$ with $D\in N^1(X)_{\Q}$ and $\deg_X(h^3D)=0$ complement
$U$ in $N^1(Y)_{\Q}$, since $\deg_X(h^4)>0$.
Equation~\eqref{eq:original-base-flag-triples} implies that
all these complementary classes pair to zero with every triple
product from $U$, by the projection formula. For $w$ in the image
of $\operatorname{Sym}^2 U$, this applies to $Pw$. Thus testing
against $P,x,y$ already tests against all divisor classes, which
proves \eqref{eq:original-base-flag-three-tests}.
\end{proof}

\begin{remark}\label{rem:original-base-flag-scope}
The numerical rank statement compares $Y$ with the original
$X$ in Corollary~\ref{cor:f01-enhanced-cover}, where the
bundle $F$ is already defined on $X$. The equality
$\rho(Y)=\rho(X)+2$ refers to that flag step over the original base;
the construction gives no corresponding bound for the composite cover of
Theorem~\ref{thm:even-chern-prescription} with arbitrary prescribed
fourth class.

Formula~\eqref{eq:original-base-flag-degree} reduces the sign question. On any such fourfold the numerical middle
pairing is nondegenerate by its definition, and the summand
$hN^1(X)_{\Q}$ is nondegenerate by the ordinary divisor index theorem.
Its primitive orthogonal complement is therefore nondegenerate.
If that complement fails to be positive definite, it has a
rational vector of negative square: in particular a nonzero
isotropic vector, if present, can be perturbed along a vector
pairing nontrivially with it. Such a vector is represented by
an actual rational cycle, and \eqref{eq:original-base-flag-degree}
gives a fully primitive two-square sum of negative square on
one of the covers above. Thus nonnegativity for all such fully
primitive realized pairs would be equivalent to the numerical
primitive positivity on fourfolds; the identities do not determine the general sign.
\end{remark}

\section{A determinant and its exceptional cycle}\label{sec:determinants}

Now let $X$ be a smooth integral projective fourfold and $H$ a very ample
divisor. Pullbacks of $H$ will have the same notation. The maps used
below are unrestricted bundle maps; they are not required to preserve
the symplectic forms.

\begin{lemma}[Odd Chern classes, integrally]\label{lem:odd-chern}
A rank-four symplectic bundle $F$ satisfies $c_1(F)=c_3(F)=0$ in the
integral Chow ring.
\end{lemma}
\begin{proof}
On $W_1=\PP_{\mathrm{lines}}(F)$ let $L_1$ be the tautological line.
Reduce along $L_1$ to get a rank-two symplectic bundle $F_2$, and form
$W=\PP_{\mathrm{lines}}(F_2)$ with tautological line $L_2$. On this
two-stage projective bundle, the symplectic exact sequences give
\begin{equation}
                         c(F)=(1-c_1(L_1)^2)(1-c_1(L_2)^2).
\end{equation}
Both projective bundle pullbacks are injective on integral Chow groups.
The odd components therefore vanish on $X$. Self-duality alone would
only show that these components are killed by two.
\end{proof}

\begin{lemma}[Admissible twists]\label{lem:twists}
For any fixed finite collection of bundles $F_i$, all sufficiently large
integers $t$ make every $F_i(tH)$ generate first jets at each closed point
and satisfy
\begin{equation}\label{eq:negative-vanishing}
 H^1(X,\OO_X(-4tH))=0,\qquad H^2(X,\OO_X(-8tH))=0.
\end{equation}
In particular such $t$ may be chosen positive and even.
\end{lemma}
\begin{proof}
For large $t$, each $F_i((t-1)H)$ is generated. At a point $x$, multiply
sections spanning its fibre by sections of $\OO_X(H)$ to prescribe
values. Sections of $\OO_X(H)$ vanishing at $x$ have differentials
spanning the cotangent space, since $H$ is very ample. Their products
with the chosen bundle sections prescribe derivatives without changing
the values. This proves the first-jet assertion at each point; no
interpolation at several distinct points is required.
The two vanishings follow by Serre duality and Serre vanishing for
$\omega_X(4tH)$ and $\omega_X(8tH)$.
\end{proof}

\begin{proposition}[Determinant and exceptional cycle]\label{prop:determinant}
Let $F$ be rank-four symplectic, $z=c_2(F)$, and $t>0$ even and
sufficiently large as in Lemma~\ref{lem:twists}. Set $A=F(tH)$.
A general map $\phi:\OO_X^4\to A$ has a normal integral determinant
divisor $D$ of class $4tH$, with only ordinary double points.
Its corank-two scheme $Z$ is finite and reduced and is exactly its
singular locus. The incidence of kernel lines
\begin{equation}
 Y=\{(x,\ell)\in X\times\PP^3:\ell\subset\ker\phi_x\}
\end{equation}
is a smooth integral projective threefold and a small resolution of $D$.
Its exceptional curves are $C_p\simeq\PP^1$, one for each $p\in Z$.
Let $\pi:Y\to X$ be the composite map and $\xi$ the hyperplane class
from $\PP^3$. The integral divisor class $R=\xi-(3t/2)H$ satisfies
\begin{align}
 \pi_*[Y]&=4tH,&\pi_*R&=z,&
 \pi_*R^2&=-5t^3H^3-tHz,\label{eq:single-push}\\
 \pi^*z&=4tHR+\sum_{p\in Z}[C_p],&&&
 \deg_{C_p}R&=1.\label{eq:exceptional-identity}
\end{align}
In \eqref{eq:exceptional-identity} the equality is in $\CH^2(Y)$ and
pullback uses the Chow ring of the smooth $X$. The integral zero-cycle
of nodes has class
\begin{equation}\label{eq:node-cycle}
                 [Z]=z^2+4t^2H^2z+20t^4H^4\quad\text{in }\CH^4(X).
\end{equation}
\end{proposition}
\begin{proof}
The affine parameter space is $\mathcal M=H^0(X,A)^4$. First-jet
generation permits independent matrix values and their four first
derivatives at every fixed point. The matrix stratum of corank $a$ has
codimension $a^2$. Corank at least three thus costs at least nine
conditions. At corank one, failure of transversality to the determinant
costs four derivative conditions in addition to the value condition,
for a total of five. At corank two, the normal space to the rank-two
stratum is four-dimensional; noninvertibility of the normal derivative
costs one further condition, again giving five. Allowing the point to
vary in dimension four still gives bad incidences of dimension less
than $\dim\mathcal M$. Exclude the closures of their images.

At a remaining corank-two point, invert a complementary $2$ by $2$
minor and eliminate its rows and columns. The four entries $a,b,c,d$ of
the residual block are regular parameters. The determinant equation,
up to a unit, is $ad-bc=0$. Its projective tangent cone is a smooth
quadric even in characteristic two, because its four derivatives do not
vanish simultaneously at a projective point. These are ordinary double
points and the corank-two scheme is reduced.

A general determinant is not identically zero: an invertible value can
be prescribed at a fixed point. Its zero locus is nonempty, since the
determinant line $\OO_X(4tH)$ is ample and nontrivial. The divisor is
Cohen--Macaulay and regular outside finitely many points, hence normal.
The divisor sequence and \eqref{eq:negative-vanishing} give
$H^0(D,\OO_D)=k$. It is connected, and a connected normal scheme is
integral here.

Off $Z$, the incidence is the graph of the kernel line. At a node, its
kernel-line chart $[1:u]$ has equations
\begin{equation}
                            a+bu=0,\qquad c+du=0.
\end{equation}
They give smooth coordinates $b,d,u$ in the local \'etale model. The
other chart is analogous. The fibre is $\PP^1$, and each point on it
lies in the closure of the graph. Thus $Y$ is smooth and integral,
projective, and has exactly the stated exceptional curves and no
exceptional divisors.

The incidence is a regular zero locus of the rank-four bundle
$A\boxtimes\OO_{\PP^3}(1)$. In the product its class is
\begin{equation}\label{eq:incidence-polynomial}
                    [Y]=\sum_{j=0}^4c_{4-j}(A)\xi^j.
\end{equation}
Taking coefficients of $\xi^3$ gives $\pi_*\xi^j=c_{j+1}(A)$ for
$0\leq j\leq3$. Lemma~\ref{lem:odd-chern} and the integral twist
formulas give
\begin{equation}\label{eq:twisted-chern}
 c_1(A)=4tH,\qquad c_2(A)=z+6t^2H^2,\qquad
 c_3(A)=2tHz+4t^3H^3.
\end{equation}
Therefore
\begin{align}
 \pi_*R&=c_2(A)-\frac{3t}{2}Hc_1(A)=z,\\
 \pi_*R^2&=c_3(A)-3tHc_2(A)+\frac{9t^2}{4}H^2c_1(A)
                        =-5t^3H^3-tHz.
\end{align}
All displayed coefficients are integers because $t$ is even.

It remains to verify the exceptional correction and its multiplicity.
On $Y$, let $U=\OO_Y^4/\OO_Y(-\xi)$. The induced map $U\to\pi^*A$
has ranks three and four and drops rank precisely on the exceptional
curves. After elimination in the chart above, its residual column has
entries $b,d$. The rank-drop ideal is $(b,d)$, the reduced exceptional
curve ideal.

To compute its class directly, set $q:\PP_{\mathrm{lines}}(U)\to Y$
and let $u$ be the dual tautological class. The kernel-line incidence
there is the zero locus of a section of $q^*\pi^*A\otimes\OO(u)$.
It maps isomorphically onto the reduced union of exceptional curves:
the kernel has dimension one, and local elimination verifies the
scheme structure. It has the expected codimension four. Since
$c(U)=(1-\xi)^{-1}$, the projective bundle formula gives
\begin{equation}
 q_*u^2=1,\qquad q_*u^3=-c_1(U),\qquad
 q_*u^4=c_1(U)^2-c_2(U)=0.
\end{equation}
Pushing its top Chern class down yields
\begin{equation}
 \sum_{p\in Z}[C_p]=\pi^*c_2(A)-\pi^*c_1(A)c_1(U)
                   =\pi^*z+6t^2H^2-4tH\xi=\pi^*z-4tHR.
\end{equation}
This also applies when the rank-drop locus is empty. Each exceptional
line has $H$-degree zero and $\xi$-degree one, proving
\eqref{eq:exceptional-identity}. Multiply by $R$ and push to $X$:
\begin{equation}
 z^2=4tH\,\pi_*R^2+[Z]=-20t^4H^4-4t^2H^2z+[Z].
\end{equation}
This is \eqref{eq:node-cycle}, including its integral multiplicities.
It is also the expansion of the classical corank-two expression
$c_2(A)^2-c_1(A)c_3(A)$; compare \cite{KempfLaksov1974}.
\end{proof}

\section{Two divisor classes on the same surface}\label{sec:surface}

\begin{theorem}[Integral Chow identities on a common surface]
\label{thm:common-surface}
Let $F_1,F_2$ be rank-four symplectic bundles on $X$, possibly equal,
and set $z_i=c_2(F_i)$. For every sufficiently large even $t$, two
independent general maps $\phi_i:\OO_X^4\to F_i(tH)$ have determinant
divisors meeting in a smooth integral projective surface
$j:S=D_1\cap D_2\hookrightarrow X$. It avoids both node sets and
identifies with $Y_1\times_XY_2$. The two kernel lines define actual
line bundles on $S$ with Chern classes
\begin{equation}
                 R_i=\xi_i|_S-\frac{3t}{2}H|_S.
\end{equation}
Their pushforwards are
\begin{align}
 j_*R_i&=4tHz_i&&\text{in }\CH^3(X),\label{eq:surface-linear}\\
 j_*(R_i^2)&=-20t^4H^4-4t^2H^2z_i&&\text{in }\CH^4(X),
                                              \label{eq:surface-square}\\
 j_*(R_1R_2)&=z_1z_2&&\text{in }\CH^4(X).\label{eq:surface-cross}
\end{align}
\end{theorem}
\begin{proof}
Choose $t$ satisfying Lemma~\ref{lem:twists} for both bundles. Their
parameter spaces give independent first jets at each point. A matrix
of corank at least two and another of zero determinant impose at least
$4+1=5$ conditions. At two corank-one values, dependence of the two
determinant differentials costs three conditions in the space of pairs
of covectors on a four-dimensional tangent space. Together with the
two value conditions this again gives five. The incidence argument of
Proposition~\ref{prop:determinant} shows that a general pair meets
transversely and misses both node sets.

The intersection is nonempty since
$\deg_X(D_1D_2H^2)=16t^2\deg_XH^4>0$. Its ideal has a Koszul resolution
\begin{equation}
 0\longrightarrow\OO_X(-8tH)\longrightarrow\OO_X(-4tH)^{\oplus2}
 \longrightarrow\mathcal I_S\longrightarrow0.
\end{equation}
The vanishings \eqref{eq:negative-vanishing} imply
$H^1(X,\mathcal I_S)=0$. Since $S$ is nonempty and $H^0(X,\OO_X)=k$,
the ideal sequence gives $H^0(S,\OO_S)=k$. The smooth surface is
therefore connected and integral.

Both matrices have constant rank three on $S$. Their kernels are line
subbundles, and their kernel incidences map isomorphically to $S$.
This identifies the fibre product scheme-theoretically with $S$.
The line bundle defining $R_i$ is
$\OO_{\PP^3_i}(1)|_S\otimes\OO_S(-(3t/2)H)$; its exponent is integral.

The simultaneous incidence in $B=X\times\PP^3\times\PP^3$ is $S$,
the regular zero locus of the rank-eight bundle
\begin{equation}
       F_1(tH)\boxtimes\OO(1,0)\ \oplus\
       F_2(tH)\boxtimes\OO(0,1).
\end{equation}
Writing $A_i=F_i(tH)$, its class is $P_1(\xi_1)P_2(\xi_2)$, where
\begin{equation}
                       P_i(\xi_i)=\sum_{a=0}^4c_{4-a}(A_i)\xi_i^a.
\end{equation}
Pushforward to $X$ extracts the coefficient of $\xi_1^3\xi_2^3$.
Set $\lambda=3t/2$. Thus
\begin{align}
 j_*(R_1R_2)
  &=[\xi_1^3\xi_2^3](\xi_1-\lambda H)(\xi_2-\lambda H)
                                  P_1(\xi_1)P_2(\xi_2)\\
  &=(c_2(A_1)-\lambda Hc_1(A_1))
    (c_2(A_2)-\lambda Hc_1(A_2))=z_1z_2.
\end{align}
The same extraction gives
\begin{align}
 j_*R_i&=4tH(c_2(A_i)-\lambda Hc_1(A_i))=4tHz_i,\\
 j_*(R_i^2)&=4tH(c_3(A_i)-2\lambda Hc_2(A_i)
                              +\lambda^2H^2c_1(A_i))\\
           &=-20t^4H^4-4t^2H^2z_i.
\end{align}
The fundamental class used here is the class of the actual regular
zero locus of expected codimension eight. In particular no excess or
exceptional term is omitted.
\end{proof}

\begin{remark}\label{rem:two-maps}
Independence of the matrices is required also when $F_1=F_2$.
Repeating one matrix would repeat the divisor, so it would not give the
transverse surface used in the proof. The theorem concerns two bundles.
The product over $X$ of $q$ independent determinant incidences has
expected dimension $4-q$, so the same construction does not give a
surface for an arbitrary list of bundles.
\end{remark}

\section{Transporting specified classes to one surface}
\label{sec:transport}

The simultaneous prescription and the surface construction can be
performed on the same finite cover. This also records the normalization
needed to recover the product on the original fourfold.

\begin{theorem}[Two prescribed pairs and a common detector]
\label{thm:transport-common-surface}
Let $X$ be a smooth integral projective fourfold over $k$. For any
$\alpha_1,\alpha_2\in\CH^2(X)_{\Q}$ and
$\beta_1,\beta_2\in\CH^4(X)_{\Q}$ there are a finite surjection
$g:X'\to X$ with smooth integral projective source, rank-four
symplectic bundles $F_1,F_2$ on $X'$, a smooth integral surface
$j:S\hookrightarrow X'$, and integral divisor classes $R_1,R_2$ on $S$
such that
\begin{align}
 c_2(F_i)&=g^*\alpha_i,&c_4(F_i)&=g^*\beta_i,\label{eq:transport-pairs}\\
 j_*(R_1R_2)&=g^*(\alpha_1\alpha_2),&&\label{eq:transport-upstairs}\\
 (g\circ j)_*(R_1R_2)&=\deg(g)\,\alpha_1\alpha_2
                           &&\text{in }\CH^4(X)_{\Q}.
                           \label{eq:transport-downstairs}
\end{align}
The bundles and their two prescribed classes are realized on one
cover, and both divisor classes live on one surface.
\end{theorem}

\begin{proof}
Apply Theorem~\ref{thm:even-chern-prescription} to the first pair,
obtaining $g_1:X_1\to X$ and a bundle $F_1^{(1)}$.
Apply the same theorem on $X_1$ to the pair
$(g_1^*\alpha_2,g_1^*\beta_2)$, obtaining $g_2:X'\to X_1$ and $F_2$.
Put $g=g_1\circ g_2$ and $F_1=g_2^*F_1^{(1)}$. Chern-class
functoriality gives \eqref{eq:transport-pairs}.

Choose a very ample divisor $H'$ on $X'$ and a sufficiently large even
$t$ for both bundles. Theorem~\ref{thm:common-surface}, using two
independent maps, gives $S,R_1,R_2$ with
$j_*(R_1R_2)=c_2(F_1)c_2(F_2)$ integrally. Its rational form is
\eqref{eq:transport-upstairs}. Applying the projection formula to
$g_*g^*(\alpha_1\alpha_2)$ proves
\eqref{eq:transport-downstairs}, including for inseparable $g$.
\end{proof}

\begin{corollary}[Full primitivity and degree normalization]
\label{cor:transport-primitivity}
In Theorem~\ref{thm:transport-common-surface}, suppose that $h$ is an
integral ample divisor on $X$ and that
\begin{equation}
          \deg_X(h\alpha_iD)=0\quad
             \text{for every divisor }D\text{ on }X,\quad i=1,2.
\end{equation}
Then each $g^*\alpha_i$ is fully primitive with respect to $g^*h$.
Choose $H'=m g^*h$ very ample for a positive integer $m$, and use it
in the construction of $S$. With $d=\deg(g)$, $w=\deg_Xh^4$ and
$b=\deg_X(\alpha_1\alpha_2)$, the Gram matrix of $R_1,R_2$ is
\begin{equation}\label{eq:transport-gram}
                 d\begin{pmatrix}
                      -20t^4m^4w&b\\ b&-20t^4m^4w
                   \end{pmatrix}.
\end{equation}
Moreover $R_i$ is orthogonal to every divisor restricted from $X'$.
For every rational Chow class $\gamma$ on $X$,
$g_*g^*\gamma=d\gamma$; in particular $g^*$ is injective on rational
Chow, and
\begin{equation}
             \deg_{X'}(g^*\alpha_i)^2=d\,\deg_X\alpha_i^2.
\end{equation}
\end{corollary}

\begin{proof}
For every divisor $D'$ on $X'$ the projection formula gives
\begin{equation}
 \deg_{X'}(g^*h\,g^*\alpha_iD')
                         =\deg_X(h\alpha_i g_*D')=0.
\end{equation}
Finiteness makes $g^*h$ ample. Apply the linear and diagonal formulas
of Theorem~\ref{thm:common-surface} with $z_i=g^*\alpha_i$.
The mixed terms with $H'^2z_i$ have degree zero. Projection to $X$
then yields \eqref{eq:transport-gram}. The same projection formula,
using $g_*[X']=d[X]$, proves the remaining assertions.
\end{proof}

\begin{remark}
For integral $\alpha_1,\alpha_2$ one may instead stay on the original
$X$: Theorem~\ref{thm:integral-realization} and
Theorem~\ref{thm:common-surface} give $j_*(R_1R_2)=4\alpha_1\alpha_2$
in integral Chow. That construction specifies $c_2(F_i)=2\alpha_i$;
it does not prescribe their $c_4$. In the finite-cover construction,
the specified $c_4$ values do not enter the detector formulas. Their
independence is compatible with, but supplies no sign for, the product
being detected.
\end{remark}

\section{The primitive pairing and the node threshold}\label{sec:primitive}

Let $X$ be a smooth integral projective fourfold, $H$ very ample, and
$w=\deg_XH^4$. A class $z\in\CH^2(X)_\Q$ is \emph{numerically primitive
relative to $H$} if $\deg_X zHD=0$ for every divisor $D$ on $X$.
This tests all divisor classes; it does not assert that a chosen
cohomological cycle class is primitive.

\begin{corollary}[The primitive Gram matrix]\label{cor:primitive-gram}
In Theorem~\ref{thm:common-surface}, suppose $z_1,z_2$ are numerically
primitive. Put $K=20t^4w$ and $b=\deg_Xz_1z_2$. Then
\begin{equation}
 \deg_S R_i(D|_S)=0\quad(D\in\Pic(X)),\qquad
 (R_iR_j)_{i,j=1}^2=\begin{pmatrix}-K&b\\b&-K\end{pmatrix}.
\end{equation}
In particular $|b|\leq K$.
\end{corollary}
\begin{proof}
Projection gives $\deg_S R_i(D|_S)=4t\deg_Xz_iHD=0$. Taking $D=H$
makes the extra diagonal term in \eqref{eq:surface-square} vanish in
degree. Both $R_i$ are orthogonal to the ample class $H|_S$, so the
surface Hodge index theorem makes their Gram matrix negative
semidefinite. Its determinant $K^2-b^2$ is nonnegative.
\end{proof}

For the numerical Gram matrix and this bound, the weaker scalar
conditions $\deg_X(H^2z_i)=0$ suffice. Full numerical primitivity is
exactly what gives orthogonality to every ambient divisor restriction.

\begin{corollary}[The given cycles are retained]\label{cor:original-cycles}
For integral numerically primitive classes $\alpha_1,\alpha_2\in\CH^2(X)$,
there are rank-four symplectic bundles $F_i$ with $c_2(F_i)=2\alpha_i$
and, for every sufficiently large even $t$, one smooth integral surface
$j:S\hookrightarrow X$ with integral divisor classes $R_i$ such that
\begin{equation}
 j_*(R_1R_2)=4\alpha_1\alpha_2\quad\text{in }\CH^4(X),\qquad
 \deg_SR_i^2=-20t^4w.
\end{equation}
For rational classes and positive integers $a_i$ clearing their
denominators, the cross product is $4a_1a_2\alpha_1\alpha_2$ in
$\CH^4(X)_\Q$.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:integral-realization} to the two classes, followed
by Theorem~\ref{thm:common-surface}. Multiplication by $2a_i$ preserves
every primitive divisor test.
\end{proof}

The surface and its divisor classes depend on the two bundles and
matrices. Corollary~\ref{cor:original-cycles} gives the product of the
specified classes with its multiplier, rather than a canonical linear
map from the whole Chow group.

\begin{proposition}[Exact sign reformulation]\label{prop:sign-reformulation}
Let $F_1=F_2=F$, with independent matrices, and suppose $z=c_2(F)$ is
numerically primitive. Let $N_t$ be the number of nodes of either
determinant. With $K=20t^4w$,
\begin{align}
 N_t&=K+\deg_Xz^2,\label{eq:node-threshold}\\
 -\deg_S(R_1-R_2)^2&=2N_t,\label{eq:difference-norm}\\
 -\deg_S(R_1+R_2)^2&=4K-2N_t.\label{eq:sum-norm}
\end{align}
Consequently $0\leq N_t\leq2K$, and
\begin{equation}\label{eq:threshold-equivalence}
 \deg_Xz^2\geq0\quad\Longleftrightarrow\quad N_t\geq K
 \quad\Longleftrightarrow\quad
 -(R_1-R_2)^2\geq-(R_1+R_2)^2.
\end{equation}
Strict inequalities are equivalent as well.
\end{proposition}
\begin{proof}
Take degrees in \eqref{eq:node-cycle}. Primitivity removes the term
$H^2z$. Substitution of $b=N_t-K$ into the Gram matrix gives the two
norm identities. Each norm is nonnegative by the surface Hodge index
theorem. Their difference is $4(N_t-K)=4\deg_Xz^2$, which proves both identities.
\end{proof}

Nonnegativity for every primitive rational codimension-two class on
$X$ is therefore equivalent to the node threshold for all its rank-four
realizations. The analogous strict statement restricts to numerically
nonzero classes. This uses the positive factor $4a^2$ in a realized
square and does not identify numerical and homological equivalence.

The matrix condition is symmetric under $b\mapsto-b$. Equivalently,
$0\leq N_t\leq2K$ does not select a side of its midpoint $K$.
The construction supplies no proof of the threshold in
\eqref{eq:threshold-equivalence}. A negative primitive direction, if
one exists, would appear as $N_t<K$ for every sufficiently twisted
determinant realizing it.

\begin{example}[The midpoint is attained]\label{ex:midpoint}
On $\PP^4$, take $F=\OO^4$ with its standard symplectic form and
$t=2$. The required jet generation and cohomology vanishings hold.
A general determinant is an octic threefold with $320$ ordinary double
points. Two independent such determinants meet in a smooth surface of
type $(8,8)$. Its integral classes $R_i=\xi_i-3H$ satisfy
\begin{equation}
 (H|_S)^2=64,\qquad R_iH|_S=0,\qquad
 (R_iR_j)_{i,j=1}^2=\begin{pmatrix}-320&0\\0&-320\end{pmatrix}.
\end{equation}
Both norms in \eqref{eq:difference-norm}--\eqref{eq:sum-norm} equal
$640$. Here $z=0$ and $N_t=K$.
\end{example}

\section{Relation to earlier results}\label{sec:comparisons}

\subsection{Realization and isotropic reduction}
Kleiman \cite[Theorem~5.2]{Kleiman1969} works with integral Chow groups
and constructs a bundle $G$ of rank at most $d$, with lower Chern
classes proportional to hyperplane powers, such that
$(p-1)!\alpha=c_p(G)-nH^p$. In codimension two this has no factorial
loss. Theorem~\ref{thm:integral-realization} gives a symplectic bundle
and cancels the hyperplane-square term, with the multiplier two
arising from hyperbolization.

The quotient $L^\perp/L$ is the usual isotropic reduction; see, for
example, \cite[\S4.2]{DebarreKuznetsov2018}. Symplectic monads occur in
\cite[Proposition~2.4]{CostaEtAl2014} for instanton bundles on
odd-dimensional complex projective space. The monads in
\cite[\S3, equations~(29)--(30)]{TikhomirovEtAl2019} exhibit the same
quadratic twist increment in the second Chern class. Here the uniform
generation estimate and the choice of integer twists cancel the accumulated
correction, with the alternating-form argument valid in every characteristic.

\subsection{Finite roots, flags, and prescribed Chern classes}
Bloch--Gieseker \cite[Lemma~2.1]{BlochGieseker1971} give roots of line
bundles after finite surjections from smooth projective varieties in
arbitrary characteristic, as used in Lemma~\ref{lem:generated-root}.
Sumihiro \cite[Theorem~2.1]{Sumihiro1982} proves finite faithfully flat
splitting with smooth source for a given bundle. His Theorem~3.2
represents a factorial multiple of a pulled-back cycle as a signed sum
of divisor products. Polarization and interpolation yield the very
ample power expression in Lemma~\ref{lem:divisor-power-expression}.
Finite flag multisections occur in \cite[Lemma~2.3]{Sumihiro1982}
and \cite[Theorem~4.1 and Remark~4.3]{Langer2025}. The latter includes
slope control under positivity hypotheses; Lemma~\ref{lem:finite-multisection}
uses the existence and finiteness of such multisections.

The pullback of an existing bundle retains its pulled-back Chern
classes. In contrast, Theorem~\ref{thm:even-chern-prescription}
starts with an arbitrary ordered pair of rational Chow classes
and constructs one rank-four symplectic bundle realizing both.
Kleiman's fourth-class realization gives a factorial multiple with
a hyperplane-fourth-power correction and constraints on lower Chern
classes. Proposition~\ref{prop:fourth-class-controller} combines
three rank-preserving symplectic modifications with zero total $c_2$
increment and a prescribed rational fourth-power $c_4$ increment.
The generation bounds ensure that all three modifications yield
vector bundles. The intermediate second-class terms in
\eqref{eq:controller-exact-increment} enter the cancellation.
The divisor-power expression and correction of the resulting
fourth-class error then give the prescribed Chern classes; the
two-square identities follow from the symplectic flag exact sequences.

\subsection{Affine stabilization}
Symplectic cancellation and splitting on smooth affine schemes concern
stabilization. Pawar--Sarwar \cite[Theorems~4.3 and 4.7]{PawarSarwar2026}
give affine stabilization injectivity and Euler-class splitting criteria
under their stated dimension and characteristic hypotheses. For
smooth affine fourfolds over algebraically closed fields of characteristic
different from two and three, the proof of
\cite[Theorem~4.9]{BrazeltonOpieSyed2025} uses the bijection from
rank-four symplectic homotopy classes to stable classes.
Theorem~\ref{thm:rank-reduction} instead works on the original projective
variety and preserves the second Chern class; Example~\ref{ex:c4-change}
exhibits the possible variation of the fourth Chern class.

\subsection{Determinantal geometry}
The degeneracy-class identity \eqref{eq:node-cycle} is an instance
of the Porteous formula; see \cite[Theorem~10 and Corollary~11]{KempfLaksov1974}
and \cite[\S14.4]{Fulton1998}. Over the complex numbers, Wang
\cite[Proposition~3.6, Theorem~4.4, and equation~(4.3)]{Wang2020}
studies the small incidence resolution, nodality, and the
$(2,2)$-Schur class of the singular locus.
Proposition~\ref{prop:determinant} gives the local elimination in
characteristic two as well. The regular intersection in
Theorem~\ref{thm:common-surface} allows direct application of the
projective bundle formula to compute the product of the two divisor classes.

\subsection{Primitive intersection forms}
Chen \cite[Corollary~9.1]{Chen2027} states equality of numerical
and $\ell$-adic homological equivalence for rational codimension-two
cycles and strict numerical primitive positivity in the indicated
dimensions. The constructions here are independent of that result,
of a Tate theorem, and of the standard conjectures. In
Section~\ref{sec:primitive}, the surface Hodge index theorem gives the
two-sided bound on the node count, which does not determine the
threshold equivalent to numerical primitive positivity.

The fourfold results in \cite{LiuLiu2027,LiuLiuAmplification2027}
concern birational and generically finite transport, prime-field
normalization, and amplification of the numerical primitive form.
The present construction retains prescribed Chow classes and their
product on one smooth surface; nonnegativity of primitive squares
is equivalent to the node threshold in Proposition~\ref{prop:sign-reformulation}.
For threefold surface fibrations, \cite{LiuLiuSurfacePairing2027}
decomposes the prescribed codimension-two pairing into positive
summands and a generic Chow remainder. This is a different pairing
from the common-surface Gram matrix of Corollary~\ref{cor:primitive-gram}.
The degree of the finite cover is not estimated by the realization theorems.

\section*{Acknowledgments}
The authors used ChatGPT to assist with this research.

\end{document}